\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=29mm,top=25mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{tikz,microtype,flafter}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,linkcolor=black,citecolor=teal!65!black,urlcolor=teal!65!black]{hyperref}
\hypersetup{pdftitle={The Price of Budgets in Matroid Intersection},pdfauthor={Ruiyang Chen},pdfsubject={Combinatorial optimization},pdfkeywords={matroid intersection, budgeted matching, integrality gap, deterministic approximation}}
\newtheorem*{algorithmic}{Main algorithmic theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\begin{document}
\begin{center}
{\Large\bfseries The Price of Budgets in Matroid Intersection\par}
\vspace{7pt}
{\large Ruiyang Chen\par}
\vspace{3pt}
3 December 2026 \quad$\cdot$\quad Research draft
\end{center}
\begin{abstract}
We give a deterministic polynomial-time approximation scheme for maximizing profit over the common independent sets of two oracle matroids subject to a fixed number of nonnegative upper budgets. The algorithm meets every budget. At an optimal vertex of the budgeted relaxation, deleting at most $2(k-1)$ fractional labels reduces the remaining local constraints to matching on disjoint paths and even cycles, where $k\ge1$ is the number of budgets. A dyadic rounding argument on these components gives an additive loss linear in $k$ times the maximum profit and a scheme with running time $(|E|+2)^{O(k/\varepsilon)}$ times a polynomial in the input length.

For counting quotas we measure the loss against the natural linear relaxation. With one quota of capacity $B$, the worst relative loss is $1/(4\sqrt B)+O(B^{-1})$. At every capacity the worst ratio is unchanged on restricting to a single even cycle or path and isolated edges. Two disjoint quotas have a strictly greater first-order cost. A bipartite assignment instance loses $1/\sqrt{14B}+O(B^{-1})$ of its fractional value, although removing either quota restores the unrestricted integer optimum. For every fixed number of disjoint quotas the worst loss has order $B^{-1/2}$.
\end{abstract}

\section{Introduction}
Consider an assignment in which at most $B$ worker--job pairings may receive a subsidy. Before this restriction is imposed, the fractional assignment polytope is integral. Adding one row can cut an edge between two integral assignments, leaving a fractional optimum that uses exactly the subsidy allowance. How much value can this fractional solution buy? And if a second, disjoint class of assignments is also subject to a cap, can the two caps together cause a larger loss than any single cap of the same size?

Assignment is a special case of matroid intersection. A structural description of the fractional optima answers the two questions above and also gives an algorithm for arbitrary upper budgets.

\begin{algorithmic}
Let two matroids on a common ground set be given by independence oracles, with nonnegative rational profits, costs, and budget capacities. For each fixed number $k\ge1$ of budgets and each fixed $0<\varepsilon<1$, a deterministic polynomial-time algorithm returns a common independent set satisfying every budget and earning at least $(1-\varepsilon)$ times the budget-feasible integer optimum.
\end{algorithmic}

Chekuri, Vondr\'ak and Zenklusen obtained a randomized scheme for matroid intersection and a deterministic one for matching \cite[Theorems~1.2--1.3]{CVZ}. We use the face supporting a fractional optimum to construct a matching instance on a union of paths and even cycles. With one quota, an alternating exchange on one cycle determines the price of breaking an adjacency. With more budgets, a bounded number of deletions recovers paths and even cycles on which fractional profits can be rounded. This transfer makes any deterministic additive matching bound applicable in the oracle model. A direct dyadic argument on these paths and cycles gives the linear dependence on $k$ in the exponent (Corollary~\ref{cor:budget-deterministic-ptas}).

Let $M_1,M_2$ be matroids on a finite ground set $E$ and let $\mathcal I$ be their common independent sets. Write
\[
 P=\operatorname{conv}\{\mathbf 1_S:S\in\mathcal I\}.
\]
Edmonds' theorem identifies $P$ with the intersection of the two independent-set polytopes \cite{Edmonds}. For nonnegative profits $w$, nonnegative cost matrix $A$ and upper budgets $b$, define
\[
 L=\max\{w^\top x:x\in P,\ Ax\le b\},\qquad
 I=\max\{w(S):S\in\mathcal I,\ A\mathbf 1_S\le b\}.
\]
Our measure of the price of the budgets is $(L-I)/L$ for $L>0$. A \emph{counting quota} is a row $\mathbf 1_R^\top x\le B$ with integer $B\ge1$. For $k$ pairwise disjoint quota sets of equal capacity $B$, let $g_{B,k}$ be the infimum of $I/L$ over all such instances. Elements outside all quota sets are allowed. Individual labels are always used at most once.

\paragraph{One quota and two.}
The sharp extremal comparison is already visible in assignments. For one quota, every instance with a gap admits a bipartite matching instance with exactly the same fractional optimum and an integer optimum no larger. Its edges form a single alternating cycle and a set of isolates. On the cycle we can exchange entire blocks with a prescribed net red count. If breaking one adjacency in each exchange is expensive, the candidate deletions themselves form a valuable packing. Many red elements away from them form a second valuable packing, and the two packings fit together. This yields the first of the following bounds, while a pair of coupled cycles gives the second:
\begin{equation}\label{eq:main}
 1-g_{B,1}=\frac{1}{4\sqrt B}+O(B^{-1}),\qquad
 \liminf_{B\to\infty}\sqrt B\,(1-g_{B,2})\ \ge\ \frac1{\sqrt{14}}>\frac14 .
\end{equation}
In the second instance one alternating exchange changes the \emph{difference} of the two color counts. The other changes their \emph{sum}. The fractional optimum independently mixes in both directions and is unique in the interior of a square face of the unbudgeted matching polytope. The separation also holds at an explicit finite capacity. At $B=1600$ the instance loses $79/11900$ of its fractional profit, exceeding the bound $1/154$ for every single-quota instance at that capacity.

\paragraph{More budgets and strict feasibility.}
A vertex obtained by adding $k$ inequalities lies in an old face of dimension at most $k$. The tight rank constraints in the two matroids partition its fractional coordinates. Take these coordinates as edges of a bipartite graph and the partition blocks as vertices. The dimension of the face equals the cycle rank of the graph. Each block also carries a matroid minor, which records which selections in that block can be combined with selections elsewhere. This last property gives two ways of rounding. Cutting the long paths of degree-two vertices at spaced intervals gives relative loss $O(\sqrt{k/B}+k/B)$ for disjoint quotas of capacities at least $B$. For fixed $k$ the exponent of $B$ is sharp. Alternatively, deleting at most $2(k-1)$ fractional labels suffices to realize the surviving local constraints as bipartite matching. This transfers additive matching bounds to arbitrary matroid intersection. With two budgets, the small local minors admit an exact representation by slots; no deletion is needed for the extremal comparison with labeled bipartite multigraphs.

\paragraph{Prior work.}
Berger, Bonifaci, Grandoni and Sch\"afer \cite{Berger} developed the alternating-exchange approach to budgeted matching and matroid intersection. Their single-budget PTAS patches adjacent integral solutions obtained from a Lagrangian relaxation. Doron-Arad, Kulik and Shachnai subsequently gave an EPTAS for one budget \cite{Dorado}. These approximation schemes compare with the budget-feasible integer optimum. The denominator in \eqref{eq:main} is the optimum of the original polytope after it is cut by the budget. For colored matchings, Kelk and Stamoulis \cite{Kelk} study integrality gaps of the natural relaxation under color bounds. Here the capacity tends to infinity, and profits may be arbitrary.

Partition graphs for faces of common-base polytopes occur in the work of Gurjar and Thierauf \cite{GT}. Restriction and contraction along tight rank sets also underlie the iterative refinement method of Linhares et al.\ \cite{LOSZ}. We retain the matroid minor on each block to determine which choices on different parts of such a graph can be combined. A recent unrefereed manuscript \cite{Evidence} uses chains and branch vertices to sharpen additive rounding on bipartite graphs. Its Theorem~1 already gives deterministic linear additive loss on arbitrary bipartite graphs, which also suffices after our transfer. The same group used bisection and dyadic proportions in earlier work \cite{EPearly}. Our degree-two proof rounds the coordinates one binary digit at a time, as in discrepancy rounding \cite{LSV}, and uses classical Hobby--Rice bisection \cite{HR} at each binary rounding scale. It gives a separate proof for the graph class needed here.

Sections~\ref{sec:single} and~\ref{sec:separation} prove \eqref{eq:main}. Section~\ref{sec:faces} identifies the matroids carried by a low-dimensional face. We use this description for the exact two-budget reduction in Section~\ref{sec:two}, for width-dependent rounding in Section~\ref{sec:rounding}, and for the deterministic approximation scheme in Section~\ref{sec:algorithm}.

\section{The price of a single quota}\label{sec:single}

Fix a subset $R$ of red elements and an integer budget $B\ge1$. A single quota cuts a new vertex out of an edge of the original polytope. We first show that the two endpoints of this edge contain all the information needed for the worst-case comparison.

\begin{proposition}[Extremal reduction]\label{prop:one-reduction}
For every $B$, the infimum $g_{B,1}$ is unchanged if the instance is restricted to a simple bipartite matching on an even cycle or a path, together with isolated edges.
\end{proposition}
\begin{proof}
Write $n=|E|$. Add the same $n$ free dummy elements to both matroids and truncate both to rank $n$. Every common independent set extends to a common base, and every common base projects to a common independent set. Dummies have zero profit and zero cost. The common-base hull with the quota thus projects onto the original budgeted relaxation. If there is a gap, an optimal vertex in the lift lies in the relative interior of an edge between common bases $X$ and $Y$.

For matroid $i$, join $x\in X\setminus Y$ to $y\in Y\setminus X$ when $X-x+y$ is a base. The adjacency characterization for common bases gives a unique perfect matching $\pi_i$ in each exchange graph. The two matchings together form a single alternating cycle \cite[Lemma~5]{Berger}. Regard $\pi_i$ as a map from $Y\setminus X$ to $X\setminus Y$. For any $S\subseteq Y\setminus X$ its restriction to $S$ and $\pi_i(S)$ is still the unique perfect matching on those vertices: any alternative extends to one on the full exchange graph. By the exchangeability lemma \cite[Lemma~2]{Berger}, $(X\setminus\pi_i(S))\cup S$ is a base of matroid $i$. It follows that any stable set of labels in the alternating cycle, together with any subset of $X\cap Y$, is independent in both matroids.

Construct a new even cycle whose \emph{edges} represent the exclusive labels in their cyclic order, and add an isolated edge for each common label. A two-label conflict is represented by a path of length two. Give each edge its label's cost and profit. Every matching projects to an original common independent set, preserving cost and profit. By convexity the new LP optimum is at most the old value $L$. The convex combination of the two alternating matchings, with all isolated edges, recovers the optimal lifted vertex and attains $L$. Thus the integer optimum can only decrease in this reduction. Conversely, a bipartite matching is the intersection of the partition matroids on the two shores.
\end{proof}

\begin{theorem}\label{thm:single}
For one counting quota,
\[
 g_{B,1}=1-\frac{1}{4\sqrt B}+O(B^{-1}).
\]
For every $B\ge4$, the relative loss of every instance is at most $(4\sqrt B-6)^{-1}$.
\end{theorem}

\begin{proof}
Write $\Delta=L-I$ and assume $\Delta>0$. Use the cycle in the proof of Proposition~\ref{prop:one-reduction}, with low endpoint $X$ and high endpoint $Y$. Their red counts are $a$ and $a+D$. Put
\[
 K=B-a,\qquad t=K/D,\qquad s=D-K.
\]
Then $0<K<D$, and the optimal point uses $Y$ with coefficient $t$. We use $I$ for the optimum of the original instance throughout. Each selection below projects to an original common independent set.

\smallskip\noindent\emph{The price of one broken adjacency.}
Write the exclusive labels in cyclic order as $H_1,C_1,\ldots,H_\ell,C_\ell$, where $H_i$ belongs to $Y$ and $C_i$ to $X$. The two-label degenerate case cannot cross an integer budget. The signed red increments
\[
 d_i=\mathbf{1}_{R}(H_i)-\mathbf{1}_{R}(C_i)
\]
belong to $\{-1,0,1\}$ and sum to $D$. Partition the ordered pairs into $D$ consecutive nonempty blocks, each of total increment one. Cut at the first visits of the prefix sum to $1,\ldots,D-1$ and take the remaining suffix as the last block. This works even when the prefix sum backtracks.

Choose a uniformly shifted interval of $K$ consecutive blocks on the circle. Select high labels inside the interval, low labels outside, and all common labels. The red count is exactly $B$, and the expected profit before repair is $L$. The sole possible conflict is between the last low label preceding the interval and the first high label inside it. Delete the former. Let $T$ consist of the low labels at the ends of the $D$ blocks. Each is deleted by exactly one shift, so
\begin{equation}
 w(T)\ge D\Delta,\qquad |T|=D. \label{eq:boundary}
\end{equation}
Since $T\subseteq X$, we also have $I\ge w(T)$, giving $L/\Delta\ge D+1$.

\smallskip\noindent\emph{Paying for the same loss away from the boundary.}
Suppose $B\ge2D$. Among the $B+s$ red labels in $Y$, at most $2D$ are conflict neighbors of $T$. Choose a set $U$ of $n'=B+s-2D\ge s$ remaining red labels. It may include common labels. The union $T\cup U$ is conflict-free and has red count at most $D+n'=B-K$. Thus $I\ge w(T)+w(U)$. On the other hand, deleting the $s$ cheapest labels of $U$ from $Y$ gives a feasible set, so that
\[
 \frac{s}{n'}w(U)\ \ge\ w(Y)-I\ \ge\ \Delta/t .
\]
The second inequality follows from $L=(1-t)w(X)+tw(Y)$ and $w(X)\le I$. Together with \eqref{eq:boundary} this gives
\begin{align*}
 \frac{L}{\Delta}
 &\ge 1+D+\frac{B+s-2D}{st}
 =1+D+\frac{B-2D}{D\,t(1-t)}+\frac1t\\
 &\ge D+\frac{4B}{D}-6
 \ \ge\ 4\sqrt B-6.
\end{align*}
If $B\le2D-2$, then $D+1\ge B/2+2\ge4\sqrt B-6$ by completing the square. It remains to treat $B=2D-1$. Choose $s-1$ red labels $U$ of $Y$ away from $T$ and its conflict neighbors as above. Then $w(U)\le I-D\Delta$. Removing $U$ leaves $2D$ red labels in $Y$. Removing the cheapest of these as well yields a feasible set of weight at least $(1-1/(2D))(w(Y)-w(U))$. Since $w(Y)\ge I+\Delta/t$ and $t\le(D-1)/D$, we obtain
\[
 L/\Delta\ge1+(1-1/(2D))(D+1/t)\ge D+3/2=B/2+2 .
\]
This proves the finite estimate.

\smallskip\noindent\emph{An instance at the critical scale.}
Let $m=\lfloor\sqrt B\rfloor$, $D=2m$, and take a cycle of length $2D$ with alternating red and ordinary edges. Their respective profits are $1/2+1/D$ and $1/2$. Add $B-m$ isolated red edges, each of profit $1/m$. Taking the ordinary perfect matching and all isolated edges gives $I_0=D/2+(B-m)/m$. A matching with $0<r<D$ red cycle edges contains at most $D-r-1$ ordinary edges and must forgo at least $(r-m)_+$ isolated edges. Its gain over $I_0$ is at most
\[
 r/D-1/2-(r-m)_+/m\le0 .
\]
The red perfect matching, when feasible, gains one unit on the cycle and gives up $m$ isolated edges. Hence $I=I_0$. Mix the two perfect matchings equally and retain all isolates. This uses exactly $B$ red edges fractionally and gives $L=I+1/2$: a price of $1/D$ per red edge makes the two cycle profits equal and leaves positive profit on each isolate, certifying optimality. The relative loss is
\[
 \frac{1}{2m+2B/m-1}
 =\frac{1}{4\sqrt B}+O(B^{-1}),
\]
since $m+B/m=2\sqrt B+(\sqrt B-m)^2/m$. This matches the finite upper bound to first order.
\end{proof}

The coefficient has a direct interpretation for path packing. Consider a double star with a central edge of capacity $B$ and unit-capacity leaf edges. Each request joins two leaves and has unit demand and its own profit. If the request endpoint graph is bipartite, its leaf constraints and boxes describe the matching polytope. The central edge imposes the red quota on requests crossing the two stars. Conversely, the sharp example above can be realized on such a tree. Color each connected component of the endpoint graph by shores, changing shore exactly across a red edge. This assignment is consistent on the cycle because it has $2m$ red edges. Attaching each vertex as a leaf on its assigned shore realizes precisely the instance in the proof. Thus even a supply tree of diameter three attains the coefficient $1/4$. For unrestricted capacitated trees Harb gives a general $2/5$ guarantee for the natural path-packing LP \cite{Harb}.
\section{A strict separation for two disjoint quotas}
\label{sec:separation}

An alternating cycle can trade red edges for blue edges while keeping its cardinality fixed. A second cycle can trade uncolored edges for equal numbers of red and blue edges. Combining these two changes gives a larger first-order loss than is possible with one quota.

\begin{theorem}\label{thm:two-cycle-separation}
For every even integer \(m\ge 2\) and every integer \(B\ge 3m\), there is a simple bipartite matching instance with two disjoint binary quotas of capacity \(B\) whose relaxation and integer optima satisfy
\[
  L=\frac{7m}{2}+\frac{B}{m}-\frac54,
  \qquad L-I=1-\frac{1}{4m}.
\]
The unique relaxation optimum lies in the relative interior of a square face of the matching polytope. Deleting either quota restores the unrestricted integer optimum. In particular, there are instances for every sufficiently large \(B\) with
\[
  \frac{L-I}{L}=\frac{1}{\sqrt{14B}}+O(B^{-1}).
\]
\end{theorem}

\begin{proof}
Put \(\lambda=1/(4m)\) and \(a=B-5m/2\). Take two vertex-disjoint cycles and two sets of isolated edges. On the main cycle of length \(8m\), color the edges alternately red and blue and give them base weight \(3/4\). On the auxiliary cycle of length \(4m\), repeat the pattern red, uncolored, blue, uncolored and give every edge base weight \(1/4\). Add \(\lambda\) to the weight of each colored cycle edge. Finally, take \(a\) isolated red edges and \(a\) isolated blue edges, each of weight \(2\lambda\). Each quota counts the edges of its own color.

Subtract a price of \(\lambda\) for each unit of either color. Every cycle edge now has its base weight and every isolated edge has positive reduced weight. The reduced objective is maximized exactly on the square obtained by taking all the isolated edges and the segment between the two perfect matchings on each cycle. Let \(t\) denote the fraction of the red perfect matching on the main cycle and \(u\) the fraction of the fully colored perfect matching on the auxiliary cycle. The red and blue counts on the cycles are, respectively,
\[
  4mt+mu,\qquad 4m(1-t)+mu.
\]
Each has remaining capacity \(B-a=5m/2\). Both quotas are tight at \(t=u=1/2\), so this point attains the upper bound given by the reduced maximum plus \(2B\lambda\). Any optimum must attain the reduced maximum and both quota equalities, which force \(t=u=1/2\). Figure~\ref{fig:two-cycle-face} shows this intersection. The cycle base weights contribute \(7m/2\), the colored cycle edges contribute an additional \(5m\lambda\), and the isolated edges contribute \(4a\lambda\). Their sum is the asserted \(L\).

\begin{figure}[htbp]
\centering
\begin{minipage}[c]{.415\linewidth}\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
  \foreach \x/\N/\radius/\title in {0/16/1.20/Main,3.0/8/.93/Auxiliary}{
    \begin{scope}[xshift=\x cm]
      \foreach \i in {1,...,\N}{
        \pgfmathtruncatemacro{\colindex}{mod(\i-1,4)}
        \ifnum\N=16
          \ifodd\i\tikzset{ed/.style={red!70!black,very thick}}\else\tikzset{ed/.style={blue!70!black,very thick,dashed}}\fi
        \else
          \ifcase\colindex\tikzset{ed/.style={red!70!black,very thick}}\or
            \tikzset{ed/.style={gray,thin}}\or\tikzset{ed/.style={blue!70!black,very thick,dashed}}\or
            \tikzset{ed/.style={gray,thin}}\fi
        \fi
        \draw[ed] ({90-360*(\i-1)/\N}:\radius) -- ({90-360*\i/\N}:\radius);
      }
      \foreach \i in {1,...,\N}{\fill ({90-360*\i/\N}:\radius) circle (1.1pt);}
      \node at (0,-1.55) {\title};
    \end{scope}
  }
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.57\linewidth}\centering
\begin{tikzpicture}[x=6.3cm,y=3.55cm,font=\small]
  \fill[black!13] (0.375,0) -- (0.5,0.5) -- (0.625,0) -- cycle;
  \draw[black!60] (0,0) rectangle (1,1);
  \draw[->] (0,0) -- (1.07,0) node[right] {\(t\)};
  \draw[->] (0,0) -- (0,1.12) node[above] {\(u\)};
  \draw[thick,red!68!black] (0.375,1) -- (0.625,0);
  \draw[thick,blue!70!black,dashed] (0.375,0) -- (0.625,1);
  \node[anchor=east,text=red!68!black] at (0.37,0.86) {red quota};
  \node[anchor=west,text=blue!70!black] at (0.63,0.86) {blue quota};
  \fill (0.5,0.5) circle (1.8pt);
  \draw[thin] (0.515,0.50) -- (0.65,0.50);
  \node[anchor=west] at (0.65,0.50) {\((1/2,1/2)\)};
  \foreach \p/\v in {0/0,0.375/{3/8},0.625/{5/8},1/1}{
    \draw (\p,0) -- (\p,-0.025) node[below] {\(\v\)};
  }
  \draw (0,1) -- (-0.013,1) node[left] {\(1\)};
\end{tikzpicture}
\end{minipage}
\caption{Left: the cycles for \(m=2\); the isolated edges are omitted. Thick solid edges are red, dashed edges are blue, and thin edges are uncolored. Right: the square exposed by equal color prices. The lines are \(4t+u=5/2\) (solid) and \(4(1-t)+u=5/2\) (dashed). Both quotas hold in the shaded triangle.}
\label{fig:two-cycle-face}
\end{figure}

Now fix the two cycle matchings in an arbitrary budget-feasible integral solution. Write \(k_1,k_2\) for their deficiencies from sizes \(4m,2m\), respectively. For each color \(c\), let \(z_c\) be the combined cycle count minus \(5m/2\). For each color the cycle count is at most \(B\) by feasibility. Thus \(\max(z_c,0)\le a\), and an optimal completion drops exactly this many isolated edges of color \(c\). The deficit of that completion from \(L\) is
\begin{equation}
  \frac34 k_1+\frac14 k_2+\lambda\bigl(|z_R|+|z_B|\bigr).
  \label{eq:two-cycle-deficit}
\end{equation}
Indeed, for each color the isolated edges lost cost \(2\lambda\max(z_c,0)\), while the cycle premium changes by \(\lambda z_c\).

Write $r,b,u$ for the numbers of red, blue and uncolored edges in the auxiliary matching. Sum the degree bounds over the $2m$ endpoints of red edges. Each red edge is counted twice and each uncolored edge exactly once. Hence $2r+u\le2m$. The same count at the blue endpoints gives $2b+u\le2m$. Subtracting $r+b+u$ from both bounds gives $|r-b|\le 2m-r-b-u=k_2$.

If \(k_1=0\), the main perfect matching contributes an imbalance of magnitude \(4m\). Therefore \(|z_R|+|z_B|\ge |z_R-z_B|\ge 4m-k_2\), and \eqref{eq:two-cycle-deficit} is at least \(1+(1/4-\lambda)k_2\ge1\). If both deficiencies are positive, their base-weight cost alone is at least one. In the remaining case \(k_1\ge1\) and \(k_2=0\). The auxiliary perfect matching has either zero or \(2m\) colored edges, while all \(4m-k_1\) selected main edges are colored. It follows that \(z_R+z_B\) is either \(-m-k_1\) or \(m-k_1\). Thus \eqref{eq:two-cycle-deficit} is at least
\[
  \lambda m+(3/4-\lambda)k_1\ \ge\ 1-\lambda.
\]
To attain this last bound, take the fully colored auxiliary perfect matching. Select \(2m\) consecutive entries in the cyclic list of red main edges, together with all \(2m-1\) compatible blue main edges. This gives \((k_1,k_2)=(1,0)\) and \((z_R,z_B)=(m/2,m/2-1)\), and \(a=B-5m/2\ge m/2\) supplies all the necessary deletions. Its deficit is exactly \(1-\lambda\).

With either quota deleted, the unrestricted maximum is attained by using the main perfect matching in the deleted color, the fully colored auxiliary perfect matching, and all isolated edges. Finally, choose an even \(m\) within one of \(\sqrt{2B/7}\). Then \(L=\sqrt{14B}+O(1)\) and \(L-I=1+O(B^{-1/2})\), giving the claimed relative loss.
\end{proof}

\paragraph{A finite separation.}
Take \(B=1600\) and \(m=20\), and multiply all weights by \(80\). The relaxation value is \(11900\) and the integer value is \(11821\). With either quota removed the integer value rises to \(11920\). The one-quota upper bound on relative loss at this same capacity is \(1/(4\sqrt B-6)=1/154\). The two-quota instance exceeds it, since \(79/11900>1/154\).
\section{The face supporting a budgeted optimum}\label{sec:faces}

Let $M_1,M_2$ be matroids on $E$, let $P$ be the convex hull of their common independent sets, and let $w\in\mathbb{R}_{\geq 0}^E$. We write the $k$ budget inequalities as $Ax\leq b$, where $A$ and $b$ are nonnegative, and denote the fractional and integral optima by $L$ and $I$, respectively. 

Use the dummy extension and truncation of Proposition~\ref{prop:one-reduction}, with zero dummy cost in every row. The resulting common-base hull $Q$ projects onto $P$, also after imposing the budgets. By the matroid intersection theorem, $Q$ is the intersection of the two base polytopes \cite{Edmonds}.

Choose an optimal vertex $x$ of $Q\cap\{Ax\leq b\}$, and let $F$ be the smallest face of $Q$ containing $x$. Its dimension $d$ is at most $k$: if the linear space parallel to $F$ had a nonzero direction annihilating every tight budget row, small moves from $x$ in both directions would preserve feasibility. When $d=0$, $x$ itself is integral. Otherwise let $J$ be the set of coordinates equal to one and $U$ the set of strictly fractional coordinates. In both matroids contract $J$ and delete the fixed-zero elements. The remaining ground set is $U$. We use the tight-chain graph of matroid intersection, as in Gurjar and Thierauf \cite{GT}, retaining the matroid minor at each vertex.

\begin{lemma}\label{lem:facegraph}
There is a bipartite multigraph $G$ with edge set $U$ and a matroid $N_v$ on the edges incident with each vertex $v$ such that the following hold.
\begin{enumerate}
\item Every base in a convex decomposition of $x$ with positive coefficient restricts to a base of each $N_v$. Conversely, if $S\subseteq U$ is independent at each vertex, then $J\cup S$ is independent in both lifted matroids.
\item Every vertex has degree at least two. If $c$ is the number of connected components, then
\[
 |E(G)|-|V(G)|+c=d,\qquad
 \sum_{v\in V(G)}(\deg(v)-2)=2(d-c).
\]
In particular, for $T=\{v:\deg(v)\geq 3\}$ one has $\sum_{v\in T}\deg(v)\leq 6(d-c)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Consider either contracted matroid $M$ on $U$, with rank function $r$. The tight sets $S$ satisfying $x(S)=r(S)$ contain $\varnothing,U$ and are closed under union and intersection by submodularity. Choose a maximal chain $\varnothing=S_0\subsetneq S_1\subsetneq\cdots\subsetneq S_p=U$. Write $V_j=S_j\setminus S_{j-1}$. Every tight set is a union of blocks $V_j$: if a tight set $H$ split $V_j$, the tight set $S_{j-1}\cup(H\cap S_j)$ could be inserted into the chain. The tight rank equations are consequently equivalent to the block equations
\[
 x(V_j)=r(S_j)-r(S_{j-1}),\qquad 1\leq j\leq p .
\]
The right-hand sides are integral and every coordinate in $U$ is strictly between zero and one. In particular, $|V_j|\geq 2$.

Associate with $V_j$ the minor $N_j=(M|S_j)/S_{j-1}$. Every base occurring in a decomposition of $x$, after contraction, saturates the chain and restricts to a base of $N_j$ on $V_j$. Conversely, a choice of bases in all the block minors unites to a base of $M$. Indeed, a basis already chosen in $S_{j-1}$ spans that set, and adjoining a basis of $N_j$ gives an independent set of size $r(S_j)$ in $S_j$. Extend independent block choices to local bases to obtain the same implication for independence.

Take the blocks of the two chains as the two shores of $G$, and join the two blocks containing each fractional element by the edge representing that element. Applying the blockwise independence assertion separately in both matroids proves the first claim, including restoration of $J$. On the fractional coordinates, the affine hull of $F$ is specified by all tight rank equations of the two base polytopes, since the nonnegativity inequalities are strict. The block equations have coefficient matrix the vertex-edge incidence matrix of $G$. After changing the signs on one shore, it is an oriented incidence matrix, of rank $|V(G)|-c$. This gives the dimension identity. The second identity follows from the degree sum formula, and $a\leq3(a-2)$ for every integer $a\geq3$ yields the bound on $T$.
\end{proof}

For rational input this description can be found in polynomial time given independence oracles. Weighted matroid intersection gives strong optimization on $Q$ (add a sufficiently large uniform bonus to prefer common bases). Its rank inequalities have polynomial encoding length. Strong optimization--separation equivalence \cite[Theorem~6.4.9]{GLS} gives a separator for $Q$, to which we append the $k$ explicit budget tests. Optimize on the cut, fix the optimal objective by an equality, and successively maximize and fix each coordinate. This selects a vertex of the cut. All intermediate optima are attained at vertices of the original cut and hence have polynomial encoding length. The chain-cut algorithm in Section~\ref{sec:rounding} also needs a decomposition of this vertex in the uncut hull. Apply algorithmic Carath\'eodory \cite[Theorem~6.5.11]{GLS} to $Q$ with its original optimization oracle and the rational point $x$. It returns at most $N+1$ common bases with rational coefficients, where $N$ denotes the number of lifted labels. The additive transfer in Section~\ref{sec:algorithm} uses only the cut vertex and the tight chains. To construct a maximal tight chain, suppose its current member is $S$. For each $e\notin S$, find the least tight superset of $S\cup\{e\}$, which exists by intersection closure. For each $f\notin S\cup\{e\}$, minimize the submodular function $r(Z)-x(Z)$ subject to $S\cup\{e\}\subseteq Z$ and $f\notin Z$. Its minimum is zero precisely when $f$ can be excluded. The elements that cannot be excluded, together with $S\cup\{e\}$, give the least tight superset. Choose a candidate of minimum cardinality over $e$. A tight set strictly between $S$ and this candidate would supply an element with a smaller candidate. Repetition constructs the flag in polynomially many rank-oracle and submodular minimization calls.

\section{An exact reduction for two budgets}\label{sec:two}

\begin{theorem}\label{thm:two-budgets}
For any two nonnegative upper budgets, an instance on the common independent
sets of two matroids reduces to a bipartite multigraph matching instance
with the same budget capacities and LP value, and with integer optimum no
larger than the original integer optimum. Each matching edge inherits the
profit and both budget coefficients of a single label, with zero data for
dummies. In particular, the reduction preserves disjointness of binary
budget supports.

For fixed capacities, the infimum of the integer-to-LP ratio over
positive-LP instances is the same for two-matroid intersection and for
bipartite multigraph matching.
\end{theorem}

\begin{proof}
Take an optimal vertex of the budgeted common-base lift and apply
Lemma~\ref{lem:facegraph}. Let \(x\) be the lifted vertex, \(J\) its
fixed-one labels, and \(G\) the bipartite graph of fractional labels and
matroid blocks. Each label in \(G\) is an edge, and the local matroid at
a vertex is on the incident labels. A set independent in every local
matroid combines with \(J\) to give a common independent set. Every
common base in a convex decomposition of \(x\) contains \(J\) and is
locally independent. The common-base lift uses Edmonds' integrality
theorem~\cite{Edmonds}, and the tight-block description of its faces
is also used in~\cite{GT}.

If there are fractional labels, write \(c\) for the number of components
of \(G\) and \(d\) for the dimension of the minimal unbudgeted face
containing \(x\). Each vertex has degree at least two, and
\[
    \sum_{v\in V(G)}\bigl(\deg(v)-2\bigr)=2(d-c)\le 2,
\]
since \(1\le c\le d\le 2\). Thus either every vertex has degree two,
one vertex has degree four, or two vertices have degree three.
Each local matroid has neither loops nor coloops, since its base
polytope contains the strictly fractional restriction of \(x\).

We represent local independence by assigning labels to distinct
eligible slots. At degree two the matroid is \(U_{1,2}\), and both labels
use a single slot. At degree three the matroid is \(U_{1,3}\) or
\(U_{2,3}\). In \(U_{2,3}\) we may restrict any two designated labels to
distinct single slots and let the third use either slot. The same
representation works with fewer designations by allowing each
undesignated label both slots. At degree four, rank one or three gives
\(U_{1,4}\) or \(U_{3,4}\), with all slots eligible for every label.
In rank two the possible parallel-class sizes are
\((1,1,1,1)\), \((2,1,1)\), and \((2,2)\). Use two slots. In the first
case every label uses either slot. In the second case the parallel pair
is restricted to the first slot and both singletons can use either.
In the last case each parallel pair uses its own slot.
These representations follow from the description of independent pairs
as pairs from distinct parallel classes. Rank one gives a uniform
matroid because there are no loops, and rank one in the dual gives
uniformity in corank one because there are no coloops.

Choose these representations so that every label has a unique eligible
slot at one or both of its endpoints. This is automatic for labels
incident to a degree-two or rank-one vertex. A degree-four vertex has
only degree-two neighbors. With two degree-three vertices of rank two,
only labels joining them need a designation. There are at most three
such labels, so they can be assigned between the two ends with at most
two designations at each.

Create one graph vertex per slot on its original shore, and for each
fractional label join all pairs of its eligible left and right slots by
edges carrying its data. Add an isolated edge for each label in \(J\).
All variants of a label share an endpoint at its unique slot, so a
matching uses that label at most once. Its selected labels are
independent in each block by their slot assignments. They therefore
project to a common independent set after discarding dummies, even
if the matching omits some of the isolated edges. The projection
preserves profit and both costs. Conversely, any set of fractional
labels independent in every block has a representing matching, by
choosing the distinct slot assignments separately at all vertices.

In particular, every base in the decomposition of \(x\) is represented
by a matching with all the isolated edges. Their convex combination
has the same costs and profit as \(x\). In the other direction, linear
projection maps the unbudgeted matching hull into the unbudgeted
common-independent-set hull and respects the budgets. The two LP
optima are therefore equal, and integral projection proves the
inequality for the integer optima. If \(x\) is integral, the isolated
edges alone suffice. Finally, bipartite multigraph matching is itself
the intersection of two endpoint partition matroids, giving the
reverse comparison on infima.
\end{proof}

The graph can have parallel edges of different labels. The theorem
compares the infimum with the bipartite multigraph class. For rational
data the reduction is polynomial in the independence-oracle model.
Once the flags are known, the local presentations can be found by
enumerating subsets of at most four labels. The following special
case gives a simple graph.

\begin{proposition}\label{prop:exhaustive-two-colors}
Suppose the red and blue classes partition the original ground set
and the two budgets are integer upper bounds on the respective counts.
Then the same finite infimum results when restricted to simple
bipartite graphs consisting of an even cycle or a path together with
isolated edges. The cycle or path may be absent.
\end{proposition}

\begin{proof}
Let \(y\) be an optimal point of the original cut LP and let
\(q=\lceil y(E)\rceil\). Add the same single free dummy to both matroids
and truncate each extension to rank \(q\). Extend \(y\) by dummy
coordinate \(q-y(E)\). The extended vector belongs to both base
polytopes by the rank inequalities, since the dummy coordinate is
in \([0,1]\) and the total is \(q\). By Edmonds' theorem~\cite{Edmonds}
it belongs to the common-base hull. Every lifted common base projects
to an original common independent set. The two budgeted LP values
therefore agree. The case \(q=0\) is immediate.

Choose an optimal vertex in the lifted cut. Its minimal unbudgeted
face has dimension at most one if at most one quota binds. If both
quotas bind, let their capacities be \(b_{\rm R}\) and \(b_{\rm B}\).
The real mass of this vertex is \(b_{\rm R}+b_{\rm B}\), since the
colors partition \(E\). Feasibility of \(y\) and integrality of the
capacities imply \(q\le b_{\rm R}+b_{\rm B}\). Hence equality holds
and the dummy coordinate is zero. In the entire minimal face the
dummy is zero, and the sum of the two color counts is \(q\). The two
binding quota rows consequently have rank at most one on the direction
space of that face. A vertex of the cut cannot have a nonzero
direction in this space annihilated by both binding rows, so the
face again has dimension at most one.

If the vertex is fractional, Lemma~\ref{lem:facegraph} now gives just
one cycle, since its cycle rank is one and all degrees are at least
two. Each local matroid is \(U_{1,2}\), so the cycle edges themselves
represent the fractional labels. This is also the single alternating
exchange cycle for adjacent common bases~\cite[Lemma~5]{Berger}.
Add isolated edges for the fixed-one labels. Delete the dummy edge
if present, turning the cycle into a path if the dummy was on the
cycle. A two-edge parallel cycle can be represented by a two-edge
path with the same conflict. Integral vertices need only isolated
edges.

The projected matchings are common independent sets with identical
costs and profit. Conversely, the matchings representing the bases
in a decomposition of the lifted optimum retain their costs and
profit after removing the dummy. The resulting matching LP therefore
has the same value, and its integer optimum is no larger. The reverse
comparison follows from the endpoint partition matroids.
\end{proof}

\section{Relative loss for large budgets}\label{sec:rounding}

Let $k\geq1$ and put $A_k=\max\{2k,8(k-1)\}$. We first allow any budget coefficients in $[0,1]$, and permit an additive violation while rounding.

\begin{lemma}\label{lem:budget-chain-cut}
For every integer $h\geq2$, there is a common independent set of profit at least $(1-1/h)L$ whose load in each row is at most $b_i+A_k(h-1)$. With rational data the construction is deterministic and polynomial.
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:facegraph}; the integral case is immediate. In components containing branch vertices from $T$, decompose the edges into chains with both endpoints in $T$ and internal vertices of degree two. A chain may return to its initial vertex. Each remaining component is a cycle, possibly a pair of parallel edges. Index the edges of each chain and each cycle consecutively starting at one. Choose a single residue modulo $h$ and delete the edges in that residue in all lists. Averaging over residues gives a choice deleting fractional profit at most $w^\top x/h$. Take the least expensive residue.

Each surviving run in a chain has at most $h-1$ edges. In a pure cycle, the two end runs of its linear indexing can join, giving at most $2(h-1)$ edges per surviving component. This also bounds a cycle from which no edge was deleted, since then its length is less than $h$. It follows that every surviving component avoiding $T$ has at most $2(h-1)$ edges. Across \emph{all} surviving components meeting $T$, the total number of edges is at most $6(d-c)(h-1)$. Every such edge lies in a surviving end segment of a chain incident with a branch vertex; a whole uncut chain is counted at either end. The bound follows by summing $h-1$ over the branch incidences.

Restrict the bases in a decomposition of $x$ to each surviving component. Call these restrictions the configurations of the component. Choosing any one configuration per component, and restoring $J$, gives a common independent set by Lemma~\ref{lem:facegraph}: the surviving incidences at any block belong to a single component. Take one simplex of configuration probabilities per component, fix $J$, and maximize total profit over the product of simplexes subject to the original budgets. The restricted decomposition is feasible for this LP because all costs are nonnegative. Its profit is at least $(1-1/h)L$.

At an optimal vertex at most $k$ simplexes have multiple positive coordinates. Otherwise their positive supports give more than $k$ independent two-sided directions, with some nonzero linear combination annihilating the tight budget rows. In each such simplex choose a configuration of largest profit among its positive coordinates. Profit cannot decrease. The increase in any one load is at most the total number of edges in the corresponding components, since all coefficients are at most one. If these components avoid $T$, the total is at most $2k(h-1)$. Otherwise the components meeting $T$ contribute at most $6(d-c)(h-1)$ between them; there are at most $k-1$ further components, each contributing at most $2(h-1)$. Since $d\leq k$ and $c\geq1$, both cases give the asserted bound. Projecting away dummies finishes the construction.

The configuration list need only use the polynomial-size decomposition described above. Computing the cheapest residue does not require enumerating $h$ options when $h>|U|$: at least one residue then contains no edge. The remaining steps solve an explicit polynomial-size LP and select local configurations.
\end{proof}

\begin{theorem}\label{thm:disjoint-quota-width}
Suppose the rows are indicators of disjoint subsets of elements and $b_i$ are integers with $b_i\geq B\geq1$. For every integer $h\geq2$,
\[
 I\ \geq\ \frac{1-1/h}{1+A_k(h-1)/B}\,L .
\]
In particular, if $L>0$, the relative deficit is at most $2\sqrt{A_k/B}+A_k/B$.
\end{theorem}

\begin{proof}
Write $H=A_k(h-1)$ and apply Lemma~\ref{lem:budget-chain-cut}. In each class with $m_i>b_i$ selected elements keep its $b_i$ most profitable elements. Every selected element is eligible for trimming, including members of $J$. The retained class profit is at least a $b_i/m_i\geq B/(B+H)$ fraction of the previous class profit. Add these inequalities using disjointness, and retain all uncolored elements. Deletion preserves independence. Finally choose $h=1+\lceil\sqrt{B/A_k}\rceil$ and use $1-(1-u)/(1+v)\leq u+v$ for $u\in[0,1]$, $v\geq0$.
\end{proof}

\begin{corollary}\label{cor:general-budget-width}
For a fixed number $k$ of nonzero nonnegative cost rows, normalize each row by its largest element cost. If the minimum normalized budget is $B>0$, then $I\geq(1-O_k(B^{-1/2}))L$ as $B\to\infty$. The rows may overlap.
\end{corollary}

\begin{proof}
Let $H=A_k(h-1)$. Fix the set from Lemma~\ref{lem:budget-chain-cut}. For each overloaded row of current load $C>b_i$, arrange its selected positive-cost labels consecutively on a circle of circumference $C$, using their costs as interval lengths. Delete every label meeting a uniformly shifted arc of length $C-b_i$ in positive length. The deleted intervals cover that arc up to endpoints. A label of cost $a\leq1$ is deleted with probability at most $(C-b_i+a)/C\leq (H+1)/B$. Select the deletions for each overloaded row on the original set, then take their union. All budgets hold and each label is deleted with probability at most $k(H+1)/B$. For fixed $k$, taking $h=1+\lceil\sqrt B\rceil$ gives the claim. Deterministically, choose a least-profit deletion arc in each row by scanning its interval endpoints and their translates. The total profit lost by the union is at most the sum of the rowwise minima, which obeys the same bound.
\end{proof}

\section{Transferring additive matching bounds}\label{sec:algorithm}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.86cm,y=.72cm,font=\small,
  leftblock/.style={circle,fill=black,draw=black,inner sep=1.65pt},
  rightblock/.style={circle,fill=white,draw=black,inner sep=1.65pt},
  cut/.style={very thick,dashed,teal!75!black}]
  \node[leftblock] (s) at (0,0) {};
  \node[rightblock] (t) at (4.1,0) {};
  \foreach \i/\y in {1/1.15,2/0,3/-1.15}{
    \node[rightblock] (a\i) at (1.45,\y) {};
    \node[leftblock] (b\i) at (2.65,\y) {};
    \draw (a\i)--(b\i);
    \ifnum\i=1 \draw[cut] (s)--(a\i); \draw[cut] (b\i)--(t);
    \else \draw (s)--(a\i); \draw (b\i)--(t); \fi
  }
  \node[above left=1pt] at (s) {$s$};
  \node[above right=1pt] at (t) {$t$};
  \draw[-{Stealth},gray,thick] (5.05,0)--(6.05,0);
  \foreach \i/\y in {1/1.15,2/0,3/-1.15}{
    \node[rightblock] (c\i) at (8,\y) {};
    \node[leftblock] (d\i) at (9.2,\y) {};
    \draw (c\i)--(d\i);
    \ifnum\i>1
      \node[leftblock] (e\i) at (6.8,\y) {};
      \node[rightblock] (f\i) at (10.4,\y) {};
      \draw (e\i)--(c\i); \draw (d\i)--(f\i);
    \fi
  }
\end{tikzpicture}
\caption{A face graph of cycle rank two, with one matroid on each shore (black and white vertices). The local minors at $s$ and $t$ are $U_{2,3}$; all others are $U_{1,2}$. After removing the two dashed labels, each remaining pair at $s$ or $t$ is independent and can be split between two private vertices. Matchings on the right are exactly the surviving locally independent selections.}
\label{fig:face-transfer}
\end{figure}

We now allow arbitrary nonnegative costs. Write $W=\max_{e\in E}w_e$, with $W=0$ on an empty ground set. Figure~\ref{fig:face-transfer} illustrates the local decision once a block has degree two. If the two surviving labels are independent, their incidences can be separated.

\begin{theorem}\label{thm:additive-budget-transfer}
Fix $k\ge1$ and $C_k\ge0$. Suppose that on every simple bipartite graph of maximum degree two with $k$ budget rows, some budget-feasible matching earns at least the cut matching-LP optimum minus $C_kW$. Then two-matroid intersection with the same number of rows satisfies
\[
 I\ \geq\ L-\bigl(2(k-1)+C_k\bigr)W .
\]
For rational data a deterministic algorithm for the matching guarantee gives a deterministic algorithm for this guarantee with polynomial overhead.
\end{theorem}

\begin{proof}
Take the graph of Lemma~\ref{lem:facegraph}. If $x$ is integral there is nothing to prove. At each branch vertex $v$ mark any $\deg(v)-2$ incident labels and remove the union $D$ of the marked labels. Then $|D|\le 2(d-c)\leq2(k-1)$.

Every block minor now has at most two surviving elements. Each is a nonloop because its marginal at $x$ was positive. To test a surviving pair $e,f$ in $N_j=(M|S_j)/S_{j-1}$, greedily compute a basis $Q_{j-1}$ of $S_{j-1}$ in the contracted matroid $M$. The pair is independent in $N_j$ precisely when $Q_{j-1}\cup\{e,f\}$ is independent in $M$. This last test takes one oracle call in the lifted matroid, with $J$ adjoined.

For a dependent pair, retain one matching vertex for the two incidences. The restriction $x|_{V_j}$ is a convex combination of bases of $N_j$ by Lemma~\ref{lem:facegraph}. Its rank inequality on the dependent nonloop pair gives $x_e+x_f\le r_{N_j}(\{e,f\})=1$. For an independent pair, split its incidences between two private vertices on the same shore. Give a singleton its own vertex and omit empty blocks. In the resulting bipartite multigraph, matchings select exactly the label sets independent in every surviving block. Every vertex has degree at most two, so two parallel edges must form a component by themselves. Replace that component by a path of two edges, one for each original label with its original data. On either component the matching polytope is the triangle $x_e,x_f\ge0$, $x_e+x_f\le1$. The resulting graph $H$ is a disjoint union of simple paths and even cycles.

Keep $J$ and deduct its costs from the budgets. The remaining budgets are nonnegative. The retained coordinates of $x$ satisfy the matching degree inequalities and the residual budgets. Thus the residual matching LP has value $L_H$ satisfying
\[
 w(J)+L_H\ \ge\ L-\sum_{e\in D}w_ex_e .
\]
Every feasible matching in $H$ combines with $J$ and projects to an original budget-feasible common independent set. The loss on $H$ is at most $C_kW$, and the deleted fractional profit is at most $|D|W$. This proves the claim.
\end{proof}

\begin{corollary}\label{cor:budget-deterministic-ptas}
For any fixed $k$, maximizing a nonnegative profit over the common independent sets of two independence-oracle matroids under $k$ nonnegative rational upper budgets admits a deterministic polynomial-time approximation scheme with $(|E|+2)^{O(k/\varepsilon)}\operatorname{poly}(\text{input length})$ running time for $k\ge1$.
\end{corollary}

\begin{proof}
Proposition~\ref{prop:dyadic} below applies directly to the graph $H$ of Theorem~\ref{thm:additive-budget-transfer}, with $C_k=4k+5$. The resulting additive loss is $D_kW$, where $D_k=6k+3$. The rounding takes $(|E|+2)^{O(k)}$ times a polynomial in the input length.

Fix $0<\varepsilon<1$ and set $t=\lceil D_k/\varepsilon\rceil$. Enumerate every budget-feasible common independent set $S$ of size at most $t$ as a candidate. For each such $S$ of size $t$, contract $S$ in both matroids, subtract its costs from the budgets, and discard all remaining elements of profit strictly larger than the smallest profit in $S$. Run the additive algorithm on the residual instance and restore $S$. Return the best feasible candidate.

If an optimum $O$ has at most $t$ elements, it was enumerated. Otherwise one enumerated $S$ comprises $t$ heaviest elements of $O$. All remaining elements of $O$ survive, and every residual profit is at most $w(S)/t$. The residual LP value is at least $w(O)-w(S)$. The algorithm therefore obtains profit at least $w(O)-D_kw(S)/t\geq(1-\varepsilon)w(O)$. The enumeration has $(|E|+2)^{O(k/\varepsilon)}$ choices. The polynomial overhead in Theorem~\ref{thm:additive-budget-transfer} and the residual matching computation preserve the stated time bound.
\end{proof}

\paragraph{Comparison with the matching bound of \cite{GRSZ}.}
In the published version, Fig.~4 starts from an optimum $x^*$ of the budgeted matching LP. Its Merge contract and (4)--(5) on p.~546 give componentwise feasibility and the lower profit estimate $w^\top x^*-(k+3)k^2 W/(k+1)$. The direction in the statement of Theorem~4.5 is reversed, while Corollary~4.11 has the lower-bound direction. Our proof uses the following rounding argument, which explicitly accounts for the junction between the first and last edges of each even cycle.\footnote{For the interval construction on p.~548 of \cite{GRSZ}, consider two disjoint four-cycles, each ordered from a selected edge of $(1,0,1,0)$, and concatenate their unit edge cells on $[0,8]$. Switching to the complementary matchings on $[3/2,13/2]$ produces $(1,1/2,0,1)$ and $(0,1,1/2,0)$. Clearing the two fractional entries leaves a conflict on the first cycle. This concerns the stated repair for an arbitrary interval in a fixed ordering. It leaves open the choice of a different interval attaining the desired moments.}

\begin{proposition}[Rounding on paths and even cycles]\label{prop:dyadic}
Let $x$ be a fractional matching on a simple bipartite graph of maximum degree two. For $k\ge1$ nonnegative cost rows and nonnegative profits bounded by $W$, there is a matching of cost at most $Ax$ coordinatewise and profit at least $w^\top x-(4k+5)W$. For rational input it can be found deterministically in $(|E|+2)^{O(k)}\operatorname{poly}(\text{input length})$ time.
\end{proposition}

\begin{proof}
Write $n=|E|$ and $d=k+1$. The empty graph is immediate. Order the edges component by component, following each path and cutting the cyclic order of each cycle at one vertex, its seam. Give the edges signs $\eta_e=\pm1$ alternating along each component. These signs alternate across every seam because the cycles are even. Choose $h\ge1$ minimal with $2^h\ge n$. Round all coordinates down to multiples of $2^{-h}$, losing at most $W$ and preserving feasibility.

At scale $\delta=2^{-j}$, $j=h,\ldots,1$, let $z$ be the current feasible vector. Keep every even multiple of $\delta$ fixed for the moment. Call the odd multiples active. On a line of $n$ consecutive unit cells, put the vector density $\eta_e(A_{\cdot e},w_e)$ on each active cell $e$ and zero elsewhere. The Hobby--Rice theorem \cite{HR} gives a sign function with at most $d$ switches whose integral against each of these $d$ densities is zero. On an active cell let the provisional change be $\delta\eta_e$ times the integral of the sign on that cell. Thus all costs and profit are preserved provisionally. A cell without an interior switch has changed by exactly $+\delta$ or $-\delta$. Round each active cell containing an interior switch instead to $z_e-\delta$. Costs can only decrease, all coordinates are now multiples of $2\delta$ in $[0,1]$, and the profit sacrificed is at most $2\delta W$ per such cell.

Consider a vertex with two incident edges. If one is inactive and the other active, the previous degree sum is an odd multiple of $\delta$ and hence at most $1-\delta$. If an active cell was rounded down because of an interior switch, its decrease offsets any increase of its neighbor. For two other active cells with the same sign of the sign function, the alternating edge signs cancel. A violation can therefore occur only at a boundary between consecutive cells where the sign switches, or at the seam of a cycle whose first and last cells have different signs. At a violated vertex the excess is exactly $2\delta$, since its degree sum is on the new grid and could increase by at most $2\delta$. Reduce one positive incident coordinate by $2\delta$ whenever a violation remains. This restores feasibility and can only reduce loads.

Charge each active cut cell and each violated ordinary boundary to a distinct switch. Charge each violated seam to any switch inside that cycle's linear list. Distinct cycles have disjoint lists, so the total number of charges is at most $2d$. Profit loss at this scale is at most $4d\delta W$. Summing $\sum_{j=1}^h2^{-j}<1$ and including the initial truncation proves the bound.

For an implementation, enumerate the initial sign and the ordered list of at most $d$ switch locations, recording only whether a switch is on a cell boundary or in a given cell. Repeated interior locations in one cell are allowed. These data determine every rounded coordinate: an active cell with any interior switch is rounded down, and elsewhere the sign is determined by parity. Repair violated vertices in a fixed order and test the resulting costs and profit against the start of the scale. The preceding argument guarantees that some candidate meets all the bounds. There are $(n+2)^{O(d)}$ candidates per scale and $O(\log(n+2))$ scales.
\end{proof}

A direct application is maximum-profit branching with resource budgets. On a directed graph, take the graphic matroid of the underlying undirected multigraph and the partition matroid allowing at most one arc into each vertex. Their common independent sets are precisely the directed branching forests. With a fixed number of nonnegative resource budgets, the algorithm returns a branching forest within all budgets and of profit at least $(1-\varepsilon)I$. The ability to omit arcs is used when conflicting or overly expensive elements are deleted.

\section{Further questions}
The leading coefficient for two disjoint quotas remains open. The example in Section~\ref{sec:separation} gives a lower bound on the limit inferior; proving existence of the limit would already sharpen the width estimate. The finite extremal reduction to bipartite multigraphs allows this question to be studied without matroid oracles. One distinction matters even for matchings: if every edge is required to have a color, the uncolored alternatives in the second cycle disappear, and the extremal reduction simplifies to a single alternating structure.

A separate question concerns the regime in which the number of disjoint quotas grows with their minimum capacity. A single active quota suffices for a lower bound of order $B^{-1/2}$, while the rounding bound permits a loss of order $\sqrt{k/B}$ when $k=o(B)$. Determining the joint dependence requires examples or rounding arguments that track how many quotas can contribute simultaneously.
For general costs one can instead ask for the smallest possible coefficient of $W$ in a strict additive guarantee. Even a collection of isolated matching edges requires a coefficient of at least $k$ in the worst case \cite{Evidence}. Give each of $k$ rows its own pair of unit-profit edges of unit cost and budget $2-\eta$, where $0<\eta<1$. The fractional optimum exceeds the integer optimum by $k(1-\eta)$, although every edge is individually feasible. Theorem~\ref{thm:additive-budget-transfer} and Proposition~\ref{prop:dyadic} give coefficient $6k+3$ for arbitrary two-matroid intersection.

\section*{AI disclosure}
Under the contributor's direction, OpenAI models developed the proofs and constructions, prepared the finite computational checks, and drafted and revised the manuscript. Gemini provided comments on a previous draft, including the treatment of parallel edges and the oracle implementation in Section~\ref{sec:algorithm}. The computational checks concern specific examples and small matroids. The general theorems are established by the arguments in the text.

\providecommand{\refdoi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\end{document}